\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[width=147mm,height=231mm,centering,headsep=6mm,footskip=11mm]{geometry}
\usepackage{enumitem,booktabs,xcolor}
\definecolor{navy}{HTML}{20496A}
\usepackage[unicode,colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Leandro Arosio and Matteo Fiacchi}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\OO}{\mathcal O}
\newcommand{\m}{\mathfrak m}
\newcommand{\mult}{\mathfrak M}

\newcommand{\Rea}{\operatorname{Re}}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\Lip}{Lip}

\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\newcommand{\xh}{\widehat x}
\newcommand{\phh}{\widehat\ph}
\newcommand{\nuh}{\widehat\nu}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\newcommand{\I}{\mathcal I}
\newcommand{\hh}{\mathfrak h}
\newcommand{\Lc}{\mathcal L}
\newcommand{\D}{\Delta(M,x)}
\title{Alexander's theorem for pseudoconvex domains of finite type}
\hypersetup{pdftitle={Alexander's theorem for pseudoconvex domains of finite type}}
\author{Leandro Arosio}
\address{Dipartimento di Matematica, Universit\`a degli Studi di Roma Tor Vergata,
Via della Ricerca Scientifica 1, 00133 Roma, Italy}
\email{arosio@mat.uniroma2.it}
\author{Matteo Fiacchi}
\address{Dipartimento di Matematica, Universit\`a degli Studi di Roma Tor Vergata,
Via della Ricerca Scientifica 1, 00133 Roma, Italy}
\email{fiacchi@mat.uniroma2.it}
\date{}
\begin{document}
\begin{abstract}
We prove that every proper holomorphic self-map of a smoothly bounded pseudoconvex domain of finite D'Angelo type in $\C^n$, $n\ge2$, is an automorphism. The local result concerns an ergodic measure on a compact invariant set of regular points of a hypersurface map with holomorphic Taylor series. If the normal exponent vanishes, all exponents vanish. Otherwise the ratios of the normal exponent to the complex Lyapunov exponents recover the full Catlin multitype almost everywhere. The proof uses multiplication in a finite jet algebra and gives a formula for contact with arbitrary holomorphic curves. In the presence of branching, the essential type produces an invariant set of positive entropy. At a repelling periodic point in this set we realize the homogeneous defining jet as an exact local model. Its dilations rule out branching.
\end{abstract}
\maketitle

\section{Introduction}

Alexander's theorem on the ball \cite{Alexander} led to the question of when every proper holomorphic self-map of a smoothly bounded domain in several complex variables is an automorphism. Pinchuk \cite{Pinchuk} settled the strictly pseudoconvex case. Bedford and Bell \cite{BB} proved rigidity for bounded pseudoconvex domains with real analytic boundary. The corresponding question for smooth pseudoconvex domains of finite type is stated in \cite[\S7.3, after Theorem 7.11]{PSS}. Results under symmetry assumptions include those of Coupet, Pan and Sukhov \cite{CPS} and Janardhanan \cite{Jan}. Opshtein \cite{Ops} studied the problem through the dynamics of the boundary map.

Throughout, smooth means $C^\infty$. A smoothly bounded domain is bounded and has smooth boundary. We use D'Angelo $1$-type \cite{DA} at every boundary point.

\begin{theorem}\label{rigidity}
Let $D\subset\C^n$, $n\ge2$, be a smoothly bounded pseudoconvex domain of finite type. Every proper holomorphic map $f\colon D\to D$ is a biholomorphism.
\end{theorem}
The proof gives a slightly more general statement.
If $D\subset\C^n$, $n\ge2$, is a smoothly bounded domain
of finite D'Angelo type, every proper holomorphic self-map
of $D$ which extends smoothly to $\overline D$ is a
biholomorphism, without any pseudoconvexity assumption.
Indeed, in the proof of Theorem~\ref{rigidity},
pseudoconvexity is used only to obtain smooth boundary
regularity of the map.

Branching forces a superlevel set of a boundary invariant to have infinitely many connected components. On a real analytic boundary one can exploit finiteness of components of compact semianalytic sets. In the smooth problem we will only need one connected relative neighbourhood at a suitably chosen accumulation point. Our way of finding this point is to relate the entire Lyapunov spectrum to orders of contact.

\subsection{The local theorem}
Let $M$ be a smooth real hypersurface in $\C^n$, $n\ge2$, with defining function $\rho$ near a compact set $K\subset M$. Write
\[
  \D=\sup_\gamma\frac{\ord_0(\rho\circ\gamma)}{\ord_0(\gamma-x)},
\]
where $\gamma\colon(\C,0)\to(\C^n,x)$ ranges over nonconstant holomorphic curve germs. The order of a smooth germ is the least total degree of a nonzero Taylor term, with value $+\infty$ for a flat germ. For a vector we take the minimum of the component orders.

Let $F$ be smooth on a neighbourhood of $K$, carry $M$ into itself there and have holomorphic Taylor series at the points of $K$. Put $\ph=F|_M$ and assume that $\ph(K)=K$ and $DF_x\in\mathrm{GL}(n,\C)$ for $x\in K$. Smooth division gives
\begin{equation}\label{division}
  \rho\circ F=h\rho\quad\text{near }K.
\end{equation}
We assume $\mu(x):=h(x)>0$ on $K$. For an ergodic $\ph$-invariant probability $\nu$ supported on $K$ put
\[
  \chi=\int_K\log\mu\,d\nu .
\]
This is the exponent of the real normal quotient. Replacing $\rho$ by a positive smooth multiple adds a coboundary to $\log\mu$.

Write $\mult(M,x)=(m_1,\ldots,m_n)$ for Catlin's multitype in nondecreasing order, \emph{including} the normal entry $m_1=1$. We recall the distinguished weight definition in Section~\ref{geom}.

\begin{theorem}\label{spectrum}
Suppose $M$ is of finite type at each point of $K$. Let $\lambda_1,\ldots,\lambda_n$ be the Lyapunov exponents of $DF$ with complex multiplicity.
\begin{enumerate}
\item If $\chi=0$, all the exponents vanish.
\item If $\chi\ne0$, for $\nu$-almost every $x$ the exponents can be numbered so that
\begin{equation}\label{spectral}
 m_j=k_j:=\frac{\chi}{\lambda_j}\in\N,\qquad
 1=m_1<m_2\le\cdots\le m_n=\D .
\end{equation}
There are holomorphic coordinates $Z$ centred at such an $x$
in which  every nonconstant holomorphic curve germ $\gamma$ through $x$ satisfies
\begin{equation}\label{contact}
 \ord_0(\rho\circ\gamma)=
 \min_{1\le j\le n}\bigl\{m_j\,\ord_0(Z_j\circ\gamma)\bigr\}.
\end{equation}
\end{enumerate}
In particular, if any exponent is positive then all exponents are positive.
\end{theorem}

The theorem is local along orbits. It requires neither pseudoconvexity nor a prescribed multitype stratum. Its proof has two steps. The Oseledets splitting on an algebra of jets respects multiplication. Lifting both linear covectors and a conormal generator makes a defining jet homogeneous with respect to the exponents. A cancellation in the first possible degree along a curve would then produce a monomial curve annihilating the entire defining jet. This is excluded by choosing the jet order larger than the type.

\subsection{From exponents to rigidity}
Assume that $f$ in Theorem~\ref{rigidity} branches. Using essential type we construct a compact completely invariant set $K$ in the boundary. The boundary map is regular and exactly $d$-to-one there, where $d=\deg f>1$. We obtain an ergodic measure of positive entropy on $K$ by counting inverse images and applying the variational principle. Ruelle's inequality and Theorem~\ref{spectrum} imply positivity of every tangent exponent. A recurrent prehistory gives a repelling periodic point in $K$. The inverse return germ is a CR contraction. In Section~\ref{dilations} we lift the jets of Section~\ref{jets} to smooth functions, preserving the products in the defining equation. The resulting dilations have weights $1/m_j$ and connect nearby points of the superlevel set to the periodic point.

\subsection{AI declaration}
At the end of 2025 the authors obtained a partial version of Theorem 1.1 in dimension 2 by different methods. The present proof originated in discussions with Fable 5.2 and  Astra 6.3 aimed at completing that work, and was mainly generated by Astra 6.3. The authors are currently working on a human-written proof.
\section{Multiplication and the spectrum on finite jets}\label{jets}

\subsection{Two functorial properties}
For an invertible cocycle $A$ over an invertible ergodic probability-preserving transformation $T$, assume $\log^+\|A^{\pm1}\|\in L^1$. At a regular point write its two-sided Oseledets splitting as $V_x=\bigoplus_a V_a(x)$ \cite{Ose,Viana}. If $v=\sum_a v_a\ne0$, its two rates are
\begin{equation}\label{rates}
\begin{aligned}
 \lim_{\ell\to\infty}\ell^{-1}\log\|A_x^{(\ell)}v\|
   &=\max\{a:v_a\ne0\},\\
 \lim_{\ell\to\infty}\ell^{-1}\log\|A_x^{(-\ell)}v\|
   &=-\min\{a:v_a\ne0\}.
\end{aligned}
\end{equation}
Here $A_x^{(-\ell)}=(A_{T^{-\ell}x}^{(\ell)})^{-1}$. All statements about splittings are made on a common invariant set of full measure.

\begin{lemma}\label{functor}
Let $V,W,U$ carry such cocycles.
\begin{enumerate}
\item A uniformly bounded equivariant bundle map $P\colon V\to W$ which is linear or conjugate-linear on fibres sends $V_a$ into $W_a$. If $P$ is onto, $P(V_a)=W_a$.
\item A uniformly bounded equivariant bilinear map $B\colon V\times W\to U$ satisfies $B(V_a,W_b)\subset U_{a+b}$.
\end{enumerate}
A missing exponent space is understood to be zero.
\end{lemma}
\begin{proof}
For $v\in V_a$ with $Pv\ne0$, equivariance and boundedness give upper bounds $a$ and $-a$ for its image's two rates. Equation~\eqref{rates} puts $Pv$ in $W_a$. If $P$ is onto, decompose a lift of $w\in W_a$ and keep its $a$-component. Directness of the target splitting gives the assertion. For $B(v,w)\ne0$ the two upper bounds are $a+b$ and $-a-b$, by the bilinear norm estimate. The same argument applies.
\end{proof}

\subsection{The choice of cocycle}
Use the natural extension $(\widehat K,\phh,\nuh)$ of $(K,\ph,\nu)$. A point $\xh=(x_j)_{j\in\Z}$ satisfies $\ph(x_j)=x_{j+1}$, the map $\phh$ shifts the sequence to the left, and projection to $x=x_0$ sends $\nuh$ to $\nu$. This extension is invertible and ergodic \cite{Viana}. Pull back all bundles to $\widehat K$. The fibre over a base point is fixed, although its splitting may depend on the prehistory. The forward products of $DF$ are unchanged by this lift.

Fix $N\ge1$. In translated ambient coordinates at $x$ put
\[
  \A_x=\C[z,\bar z]/(z,\bar z)^{N+1},\qquad
  \HH_x=\C[z]/(z)^{N+1}.
\]
These are the algebra of complex-valued smooth jets and its holomorphic subalgebra. Denote their maximal ideals by $\m_x$ and $\hh_x$, respectively. Coefficient norms make multiplication a uniformly bounded bilinear map for fixed $N$.

For $y=\ph(x)$ let $G_x$ denote the inverse germ of $F$ at $y$ with $G_x(y)=x$. Its Taylor series is the formal inverse of the holomorphic Taylor series of $F$ at $x$, hence is holomorphic. Define the forward cocycle
\begin{equation}\label{inversejet}
 \Lc_{\xh}\colon\A_x\longrightarrow\A_y,\qquad
 j_x^Nu\longmapsto j_y^N(u\circ G_x).
\end{equation}
It is an algebra isomorphism commuting with conjugation, and maps $\HH_x$ onto $\HH_y$. For fixed $N$, compactness and the inverse function theorem give uniform bounds for this cocycle and its inverse. The invariant subbundles and quotients below are continuous of constant rank. Their one-step maps and inverses are bounded in induced norms.

If $E_a(\xh)$ denotes an exponent space in $\A_x$, Lemma~\ref{functor} gives
\begin{equation}\label{multiplication}
 E_a(\xh)E_b(\xh)\subset E_{a+b}(\xh),
 \qquad \overline{E_a(\xh)}=E_a(\xh).
\end{equation}
A product may vanish in the truncated algebra.

\subsection{Two lifts}
The linear quotient $\hh_x/\hh_x^2$ is the complex cotangent space. The induced map is $\ell\mapsto\ell\circ(DF_x)^{-1}$. Its $k$-step product is the dual of the inverse of $D(F^k)_x$, so its singular values are the reciprocals of those of $D(F^k)_x$ in reverse order. Thus the quotient exponents are $-\lambda_1,\ldots,-\lambda_n$.

Choose a basis of this quotient adapted to its splitting. Apply Lemma~\ref{functor} to the quotient map and to the inclusion $\hh_x\hookrightarrow\A_x$. We obtain lifts
\begin{equation}\label{lifts}
 Z_j\in\hh_x\cap E_{-\lambda_j}(\xh),\qquad 1\le j\le n .
\end{equation}
Their polynomial representatives have independent differentials at $x$ and hence define holomorphic coordinates there. Only one fibre is involved in this choice.

Put $r_x=j_x^N\rho$ and $\I_x=r_x\A_x$. The nonzero linear term of $r_x$ makes it a real coordinate in the smooth jet algebra. Consequently $\I_x$ and $\m_x\I_x$ have constant dimensions, and $\I_x/\m_x\I_x$ is a complex line generated by $[r_x]$. Equation~\eqref{division} yields
\[
  \Lc_{\xh} r_x=j_y^N\bigl((h\circ G_x)^{-1}\bigr)r_y .
\]
Both ideals are invariant and the multiplier in the quotient generators is $\mu(x)^{-1}$. The norms of the generators are bounded above and away from zero by compactness. Birkhoff's theorem gives the quotient exponent $-\chi$. Applying Lemma~\ref{functor} once more, we obtain
\begin{equation}\label{rlift}
 R\in\I_x\cap E_{-\chi}(\xh),\qquad [R]=[r_x].
\end{equation}
We can take the real part by \eqref{multiplication}. Writing $R=u r_x$, we can likewise take $u$ real, and $u(x)=1$. Thus $R$ is the jet of a smooth defining function $\widetilde\rho$ obtained from $\rho$ by multiplication by a positive unit.

\subsection{Quantization of the exponents}
Intersect the regular sets for all positive integers $N$. Fix $\xh$ in that intersection and choose $N>\D$. In the coordinates \eqref{lifts}, write
\[
  R=\sum_{1\le|\alpha|+|\beta|\le N} c_{\alpha\beta}Z^\alpha\overline Z^\beta .
\]
The displayed monomials together with the constant form a basis, since the coordinate change has invertible linear part. By \eqref{multiplication} each belongs to one exponent space. Directness of the splitting, linear independence and \eqref{rlift} imply
\begin{equation}\label{weight}
  c_{\alpha\beta}\ne0
  \quad\Longrightarrow\quad
  \sum_{j=1}^n(\alpha_j+\beta_j)\lambda_j=\chi .
\end{equation}

Write $\gamma_j(t)=Z^{-1}(te_j)$ using the polynomial representatives. This is a regular curve. The order $k_j$ of $\widetilde\rho\circ\gamma_j$ is at most $\D<N$. It is therefore detected in $R$ by some nonzero coefficient $c_{a e_j,b e_j}$ with $a+b=k_j$. In particular
\begin{equation}\label{ratios}
 k_j\lambda_j=\chi,\qquad 1\le k_j\le\D .
\end{equation}
If $\chi=0$, all exponents vanish. Suppose $\chi\ne0$. At least one $\lambda_j$ equals $\chi$ by the nonzero linear term of $R$. A linear change among the coordinates with this exponent makes the linear term $\Rea Z_1$, preserving \eqref{lifts}. Repeating the axis argument gives $k_1=1$ and $k_j\ge2$ for $j>1$. No other exponent equals $\chi$. Reorder the tangential coordinates so that $k_2\le\cdots\le k_n$.

\section{Orders of contact and Catlin multitype}\label{geom}

For $\chi\ne0$, equations \eqref{weight} and \eqref{ratios} imply that the polynomial representing $R$ in the new coordinates is homogeneous of weight one for weights $1/k_j$. We now extract the geometric information from this fact.

\subsection{Distinguished tuples}
In Catlin's definition \cite{Cat84,Kolar}, an admissible tuple is a nondecreasing list $1\le b_1\le\cdots\le b_n\le+\infty$ such that, for each finite $b_j$, there are nonnegative integers $a_1,\ldots,a_j$ with $a_j>0$ and $\sum_{i\le j}a_i/b_i=1$. The tuple is distinguished if some holomorphic coordinates centred at $x$ make all Taylor coefficients of the defining function of weight
\[
  \sum_i(\alpha_i+\beta_i)/b_i<1
\]
vanish, with $1/\infty=0$. Multiplication by a unit leaves this condition unchanged. The multitype is the lexicographically least upper bound of the distinguished tuples. We will exhibit a distinguished tuple dominating every other one componentwise. We use reciprocal weights and include the normal direction throughout.

\begin{lemma}\label{curvelemma}
Let $k_1=1<k_2\le\cdots\le k_n$ be integers and let $N>\D$. Suppose that in holomorphic coordinates $Z$ centred at $x$ a defining function has $N$-jet represented by a polynomial $P$ all of whose terms have weight one for weights $1/k_j$. Then \eqref{contact} holds with $m_j=k_j$, and
\[
    \mult(M,x)=(k_1,\ldots,k_n),\qquad \D=k_n .
\]
\end{lemma}

\begin{proof}
Use the given coordinates, write the defining function as $\widetilde\rho$ and first test the coordinate axes. On each axis the jet must be nonzero since $N>\D$, and every surviving term has total degree $k_j$. Thus $k_n\le\D$.

Let $\gamma$ be any nonconstant holomorphic curve in these coordinates. Define
\[
 d_j=\ord\gamma_j,\qquad d=\min_j d_j,\qquad
 s=\min_j k_jd_j,\qquad I=\{j:k_jd_j=s\}.
\]
An identically zero component has order $+\infty$. For $j\in I$ let $a_j$ be the leading coefficient of $\gamma_j$. Set $\eta_j(t)=a_jt^{d_j}$ for $j\in I$, and $\eta_j=0$ otherwise. Every nonzero monomial after substitution into $P$ has order at least $s$ because $d_j\ge s/k_j$. Equality can use only the leading terms indexed by $I$. Hence the part of total degree $s$ of $P(\gamma,\bar\gamma)$ is exactly $P(\eta,\bar\eta)$.

If this polynomial vanished identically, then
\[
  \ord(\widetilde\rho\circ\eta)\ge(N+1)\ord\eta .
\]
This contradicts $N>\D$ since $\eta$ is nonconstant. Consequently $P(\gamma,\bar\gamma)$ has order $s$. The remainder has order at least $(N+1)d$, whereas $s\le k_n d\le\D d$. This proves the contact formula. Taking the supremum of $s/d$ and testing the last axis gives $\D=k_n$.

The tuple $k$ is admissible by integrality. It is distinguished since every term of degree greater than $N$ has weight at least $(N+1)/k_n>1$. Suppose $b$ is any distinguished tuple in coordinates $W$. Write $\gamma^{(i)}(t)=Z\circ W^{-1}(te_i)$. Contact with this curve is at least $b_i$ by distinguishedness, so every $b_i$ is finite. For any real $h>0$, the contact formula implies
\[
  b_i\ge h\quad\Longrightarrow\quad
  (\gamma^{(i)})'(0)\in\operatorname{span}_{\C}\{e_j:k_j\ge h\}.
\]
Indeed a nonzero $j$-component of the tangent vector would give contact at most $k_j$. The tangent vectors of the coordinate axes are independent. It follows that
\[
    \#\{i:b_i\ge h\}\le\#\{j:k_j\ge h\}.
\]
As both lists are ordered, $b_i\le k_i$ for all $i$. This proves the multitype assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{spectrum}]
For $\chi=0$ the conclusion was proved in Section~\ref{jets}. Otherwise apply Lemma~\ref{curvelemma} to $R$ using \eqref{weight} and \eqref{ratios}. A unit does not change order on a curve. The coordinates may depend on the prehistory. The conclusions require only the existence of such coordinates and concern the base point and the forward spectrum. Disintegrating $\nuh$ over $\nu$, almost every base point has a regular lift in the full measure set used above.
\end{proof}

\begin{corollary}\label{even}
Under the hypotheses of Theorem~\ref{spectrum}, suppose $\chi\ne0$. At almost every point the Catlin model has finite type at the origin. If $M$ is pseudoconvex near $K$ on the side $\rho<0$, every tangential entry $m_j$ is even.
\end{corollary}
\begin{proof}
The polynomial $P$ of Lemma~\ref{curvelemma} defines the model, up to a holomorphic shear removing pure tangential terms. In fact the normal variable occurs only in $\Rea Z_1$, and the terms beyond the given jet have weight greater than one. The proof of the lemma gives $\ord(P\circ\gamma)=\min_j k_j\ord\gamma_j$ for every nonconstant curve through zero. Thus the model itself has type $k_n$.

After the shear write the model as $\Rea w+Q(z,\bar z)=0$. Under the dilations $(w,z)\mapsto(sw,(s^{1/k_j}z_j)_{j\ge2})$, the defining function divided by $s$ converges in $C^2$ on compact sets to $\Rea w+Q$ as $s\downarrow0$, by Taylor's formula and $N>k_n$. Pseudoconvexity passes to the limit in the tangential Levi form. Thus $Q$ is plurisubharmonic. Since the shear is biholomorphic, the transformed model still has finite type at the origin. Thus \(Q\) cannot vanish identically on any tangential coordinate axis, as otherwise the model would contain a complex line through the origin. On the $j$-th tangential axis it restricts to a nonzero homogeneous subharmonic polynomial of degree $k_j$ without harmonic terms. If $k_j$ were odd, its nonnegative Laplacian would be odd, hence zero. This would make the restriction harmonic, a contradiction.
\end{proof}

\begin{corollary}\label{entropy}
Suppose $\ph$ extends to a smooth self-map of a compact hypersurface $M$ with the indicated tangent differential on $K$. If $h_\nu(\ph)>0$, then $\chi>0$ and every tangent exponent is positive. Moreover, almost everywhere,
\[
  h_\nu(\ph)\le \left(1+2\sum_{j=2}^n\frac1{m_j}\right)\chi\le n\chi .
\]
\end{corollary}
\begin{proof}
Ruelle's inequality \cite{Ruelle} gives a positive exponent on $TM$. Every exponent of this invariant subbundle occurs in the real ambient cocycle. Theorem~\ref{spectrum} therefore gives $\chi>0$ and positivity of the whole spectrum. Each complex exponent occurs twice in the real ambient cocycle and the normal quotient has exponent $\chi$. By multiplicativity of absolute determinants on a subspace and its quotient the sum of the tangent exponents is $2\sum_j\lambda_j-\chi$. Apply Ruelle's inequality again and use $m_j\ge2$ for $j>1$.
\end{proof}

\begin{example}\label{model}
For integers $a_2,\ldots,a_n\ge1$ the hypersurface
\[
   \Rea w+\sum_{j=2}^n|z_j|^{2a_j}=0
\]
is preserved by $(w,z)\mapsto(sw,(s^{1/(2a_j)}z_j)_j)$ for $s>1$. At the point mass at zero, $\chi=\log s$ and the tangential ratios are $2a_j$. If $a_2>1$, replacing $w$ by $W=w+z_2^2$ makes contact along the new $z_2$-axis equal to two. The spectrum is unchanged. This illustrates the role of lifting the linear covectors to jets.
\end{example}

\begin{remark}
If at each point of $K$ the multitype has a nonintegral entry or satisfies $m_n<\D$, the normal exponent of every ergodic measure on $K$ must vanish. Under the compactness assumption of Corollary~\ref{entropy}, the variational principle then gives zero topological entropy on $K$.
\end{remark}

\section{Essential type and boundary branching}\label{essential}

The geometric conclusion of Theorem~\ref{spectrum} holds at typical points of a measure with nonzero normal exponent. To construct the invariant set we need an integer defined at \emph{every} boundary point, including critical points. For this purpose we use essential type.

\subsection{The coefficient ideal}
Centre coordinates at $p\in M$ and write $r_p(Z,\zeta)$ for the complexified formal Taylor series of a defining function. The variables $Z$ and $\zeta$ are independent $n$-tuples. After a linear change assume $(r_p)_{\zeta_n}(0,0)\ne0$. Let $\sigma_p(\xi)=(\xi,b_p(\xi))$ be the formal parametrization given by
\[
  r_p(0,\sigma_p(\xi))=0,\qquad b_p(0)=0 .
\]
In $\OO_p=\C[[Z_1,\ldots,Z_n]]$ put
\[
 r_p(Z,\sigma_p(\xi))=\sum_\alpha c_{\alpha,p}(Z)\xi^\alpha,\qquad
 J_p=(c_{\alpha,p}:\alpha\in\N_0^{n-1}),\qquad
 e(p)=\dim_\C\OO_p/J_p .
\]
The term constant in $\xi$ is the normal equation $r_p(Z,0)$. Every coefficient vanishes at $Z=0$.

Multiplication of the series by a unit leaves its coefficient ideal unchanged, as follows by inclusion in both directions. The same holds for invertible parameter changes in $\xi$. Applying ordered products of a frame of formal vector fields tangent to $r_p(0,\zeta)=0$ and evaluating at zero gives the same ideal. In the $\xi$-coordinates these derivatives agree at each order up to an invertible linear change and lower order terms. This is the definition in \cite[\S1]{BHR} in parameters. Finite D'Angelo type implies essential finiteness \cite[\S1]{BHR}, so $e(p)$ is a positive integer in our setting.

\begin{lemma}\label{usc}
Essential type is upper semicontinuous wherever it is finite.
\end{lemma}
\begin{proof}
For $\ell\ge1$ and the maximal ideal $\m$ of $\OO_p$,
\begin{equation}\label{length}
 e(p)\ge\ell\quad\Longleftrightarrow\quad
 \dim_\C \OO_p/(J_p+\m^\ell)\ge\ell .
\end{equation}
In $\OO_p/J_p$ consecutive powers of the maximal ideal strictly decrease until they vanish, by Nakayama's lemma. Each nonzero successive quotient contributes at least one to the length. This proves \eqref{length}.

Use translated coordinates near a fixed point with the same nonzero normal partial derivative. Every fixed finite list of coefficients of $\sigma_p$ and $c_{\alpha,p}$ varies smoothly with $p$ by formal implicit differentiation. Modulo $\m^\ell$ the ideal is the span of the images of $Z^\gamma c_{\alpha,p}$ with $|\gamma|<\ell$. Any finite independent list stays independent nearby, so the dimension of this span is lower semicontinuous. Now use \eqref{length}.
\end{proof}

\subsection{Comparison under a transversal map}
Let $H\colon(\C^n,0)\to(\C^n,0)$ be a formal holomorphic map between centred coordinates at $p,q$ satisfying
\begin{equation}\label{formal}
  r_q(H(Z),\overline H(\zeta))=a(Z,\zeta)r_p(Z,\zeta),\qquad a(0,0)\ne0 ,
\end{equation}
where $\overline H$ means coefficientwise conjugation. Write $H^*J$ for the ideal generated by the pullbacks of an ideal $J$.

\begin{proposition}\label{compare}
If $e(p),e(q)$ are finite and \eqref{formal} holds, then $H$ is finite and
\[
 e(p)\ge m(H)e(q),\qquad m(H)=\dim_\C\OO_p/(H_1,\ldots,H_n).
\]
In particular $e(p)=e(q)$ if $DH_0$ is invertible, and $e(p)>e(q)$ otherwise.
\end{proposition}

In fact CR transversality gives the identity $e(p)=m(H)e(q)$ by \cite[Proposition 6.3 and Lemma 6.2(iii)]{ER}, following the hypersurface results of \cite{BR}. In normal coordinates eliminating the normal equation in $J_p$ gives the tangential coefficient ideal, up to conjugation. We give a direct proof of the inequality used here.

\begin{proof}
Set $Z=0$ in \eqref{formal}. We get $\overline H(\sigma_p(\xi))=\sigma_q(\eta(\xi))$ for a formal parameter map $\eta$ fixing zero. On restricting \eqref{formal} to $\zeta=\sigma_p(\xi)$, its left side becomes $\sum_\alpha c_{\alpha,q}(H(Z))\eta(\xi)^\alpha$. Each coefficient belongs to $H^*J_q$, since only finitely many summands contribute to it. The right side is the source series times a unit. Thus
\begin{equation}\label{inclusion}
 J_p\subseteq H^*J_q\subseteq (H_1,\ldots,H_n).
\end{equation}
In particular the last ideal has finite colength.

For the length calculation take $A=\C[[W]]$ and $B=\C[[Z]]$, with $W_i$ acting as $H_i$. The $H_i$ form a system of parameters in the regular local ring $B$, hence a regular sequence \cite{Mat}. Lifts of a basis of $B/(H)$ generate $B$ over $A$. Indeed, expand a remainder successively modulo increasing powers of $(H)$ and use completeness for the $(H)$-adic topology, which agrees with the maximal ideal topology. This gives a surjection $A^{m(H)}\to B$. The Koszul resolution of $A/(W)$ tensored with $B$ is exact in positive degrees by regularity. Hence $\operatorname{Tor}_1^A(A/(W),B)=0$. Reduction of the surjection modulo $(W)$ is an isomorphism, so its kernel vanishes by Nakayama's lemma. Thus $B$ is free over $A$ of rank $m(H)$ and
\[
  \dim_\C B/H^*J_q=m(H)\dim_\C A/J_q.
\]
Together with \eqref{inclusion} this proves the inequality. A singular differential gives $m(H)>1$ since the $H_i$ do not span the linear quotient. An invertible differential gives a formal inverse satisfying the reverse comparison.
\end{proof}

\begin{lemma}\label{cr}
A smooth local CR diffeomorphism of embedded hypersurfaces preserves essential type.
\end{lemma}
\begin{proof}
In the formal complexification of the source solve $r_p(Z,\zeta)=0$ for $\zeta_n$. In the resulting coordinates $(Z,\zeta')$ the complexified tangential $(0,1)$ fields span the derivatives in $\zeta'$ at fixed $Z$. The Taylor series of each CR component on the hypersurface is therefore independent of $\zeta'$. The components give a formal holomorphic map $H$ whose complex linear part restricts to the given real differential on $T_pM$. This restriction has real rank $2n-1$, so $DH_0$ is invertible. The target equation vanishes in the source quotient by $(r_p)$, hence is divisible by $r_p$. Its linear term is nonzero, making the factor a unit. Applying the first inclusion in \eqref{inclusion} to $H$ and its inverse gives $J_p=H^*J_q$, without any finiteness assumption.
\end{proof}

\subsection{The boundary map}
Let $D,f$ be as in Theorem~\ref{rigidity}, $M=\partial D$. Every fibre of $f$ is a compact analytic subset of $D$ and hence finite. The proper mapping theorem implies surjectivity. Let $d\ge1$ be the degree counted with holomorphic multiplicity.

Catlin's subelliptic estimates \cite{Cat87} give Condition R. The boundary regularity theorems of Bell and Catlin \cite{BC} and Diederich and Forn\ae ss \cite{DF} give a smooth extension to $\overline D$. Properness and compactness give $f(M)=M$, the reverse inclusion following by taking limits of interior preimages. Write $\ph=f|_M$. Extend $f$ smoothly to a neighbourhood of $\overline D$ \cite{Seeley}. At each boundary point its Taylor series is holomorphic, since all derivatives containing an antiholomorphic differentiation vanish on the inner side. Only smoothness of the exterior extension will be used.

Choose $\rho$ negative inside. Smooth division gives $\rho\circ f=h\rho$ near $M$. The Hopf lemma property of Baouendi, Huang and Rothschild \cite[Theorem 2]{BHR} applies since the source is essentially finite everywhere. Hence $h>0$ on $M$, with sign determined by the inner side. The critical points of $\ph$ are exactly the points where $Df$ is singular on $M$. Indeed an invertible complex differential maps the tangent spaces isomorphically and a singular one has real rank at most $2n-2$. Proposition~\ref{compare} now gives
\begin{equation}\label{drop}
 e(x)\ge e(\ph(x)),\qquad
 e(x)>e(\ph(x))\quad\Longleftrightarrow\quad x\in\Crit(\ph).
\end{equation}

Suppose the interior branch locus is nonempty. The zero set of $\det_\C Df$ in $D$ has pure dimension $n-1\ge1$ and cannot be compact. Its closure meets $M$ in $\Crit(\ph)$. Also $d\ge2$ by positivity of local holomorphic multiplicities.

\begin{proposition}\label{compact}
Under this branching assumption there exist an integer $k$ and a nonempty compact set $K\subset S=\{x\in M:e(x)\ge k\}$ such that
\begin{enumerate}
\item $\ph^{-1}(K)=K=\ph(K)$ and $K\cap\Crit(\ph)=\varnothing$,
\item each point of $K$ has exactly $d$ inverse images,
\item no point of $K$ has a connected relative neighbourhood in $S$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $k=\max_{\Crit(\ph)}e$ and $A_0=S\cap\Crit(\ph)$. The maximum exists by Lemma~\ref{usc}. At points of $A_0$ the essential type is $k$ and drops strictly. Elsewhere in $S$ it is preserved, and no point outside $S$ maps into it. Hence
\[
   \ph^{-1}(S)=S\setminus A_0 .
\]
Thus $A_0$ is closed and open relative to $S$. Put $A_j=\ph^{-j}(A_0)$. These sets are nonempty by surjectivity. Inductively $A_{j+1}$ is closed and open in $S\setminus A_0$ and hence in $S$. The sets are disjoint since an orbit leaving $S$ cannot return.

Define
\[
 K=\bigcap_{\ell\ge0}\overline{\bigcup_{j\ge\ell}A_j}.
\]
It is nonempty and compact by nestedness. It lies in $S$ and misses every $A_j$ by relative openness. A sequence of points in $A_{j_i}$ with $j_i\to\infty$ maps eventually into the corresponding sets $A_{j_i-1}$, so $\ph(K)\subset K$. Conversely, if $\ph(x)\in K$, then $x\in S\setminus A_0$ is regular. Lift a sequence of points in $A_{j_i}$ tending to $\ph(x)$ by the local inverse at $x$. The lifts belong to $A_{j_i+1}$ and converge to $x$. This gives $\ph^{-1}(K)=K$, and surjectivity gives $\ph(K)=K$.

All preimages of $y\in K$ are regular and thus finite in number by compactness. Choose disjoint inverse charts at them. By compactness of $\overline D$, all preimages of sufficiently close interior points lie in these charts. Each chart contributes one regular preimage since $h>0$. There are therefore $d$ charts.

Finally every relative neighbourhood in $S$ of a point $p\in K$ meets some $A_j$ while $p\notin A_j$. Intersection with this relatively closed and open set disconnects the neighbourhood.
\end{proof}

\section{Positive entropy and a periodic inverse branch}

We include the closing argument because the location of the periodic point matters. The point must lie in the compact set of Proposition~\ref{compact}.

\begin{lemma}\label{positive}
Let $\ph$ be a smooth self-map of a compact Riemannian manifold $M$. Suppose $K$ is nonempty, compact and completely invariant, $\ph$ is a local diffeomorphism along $K$ and every point of $K$ has $d\ge2$ preimages. Then $h_{\rm top}(\ph|_K)\ge\log d$, and there is an ergodic invariant probability supported on $K$ of positive entropy.
\end{lemma}
\begin{proof}
Distinct points of $K$ with equal image have distance at least $\eps>0$ by compactness and local injectivity. For $y\in K$ the $d^\ell$ inverse images under $\ph^\ell$ form an $(\ell,\eps/2)$-separated set. Indeed, immediately before the first coincidence of two orbits the corresponding points have the same image and are distinct. The entropy bound follows. Apply the variational principle and ergodic decomposition \cite{Walters}.
\end{proof}

\begin{lemma}\label{closing}
Let $\ph$ be a smooth self-map of a compact Riemannian manifold $M$. Let $K$ be a compact completely invariant set disjoint from $\Crit(\ph)$. Suppose an ergodic invariant probability $\nu$ supported on $K$ has strictly positive Lyapunov exponents on $TM$. Then there exist $p\in K$ and $s\ge1$ with $\ph^s(p)=p$ for which the local inverse of $\ph^s$ fixing $p$ has derivative of norm less than one at $p$.
\end{lemma}
\begin{proof}
On the natural extension put
\[
 a_L(\xh)=\left\|\bigl(D\ph^L_{x_{-L}}\bigr)^{-1}\right\| .
\]
For the inverse derivative cocycle over $\phh^{-1}$ the largest exponent is $-\lambda_{\min}<0$, where $\lambda_{\min}$ is the least tangent exponent. Thus $L^{-1}\log a_L$ tends almost everywhere to $-\lambda_{\min}$. These functions are uniformly bounded by the one-step derivative and inverse derivative bounds on $K$. Choose $L$ by dominated convergence so that $\int\log a_L\,d\nuh<0$.

Set $T=\phh^{-L}$. By Birkhoff's theorem the set where the forward $T$-average of $\log a_L$ is negative has positive measure. We do not need ergodicity of $T$. Choose $\xh$ in that set recurrent for $T$ by Poincar\'e recurrence. There are $\eps,c>0$ and $C\ge1$ with
\begin{equation}\label{products}
 \prod_{j=0}^{m-1} e^\eps a_L(T^j\xh)\le C e^{-cm}\qquad(m\ge1).
\end{equation}
Indeed, choose $\eps+c$ strictly smaller than the absolute value of the negative average and absorb finitely many initial products into $C$.

Write $y_j=x_{-jL}$ and let $g_j$ be the inverse branch of $\ph^L$ sending $y_j$ to $y_{j+1}$. There exists $\delta>0$ independent of $j$ such that $g_j$ is defined on the geodesically convex ball $B(y_j,\delta)$ and
\begin{equation}\label{localLip}
 \Lip(g_j|_{B(y_j,\delta)})\le e^\eps a_L(T^j\xh).
\end{equation}
For fixed $L$ a finite family of inverse charts over the compact set of pairs $(\ph^L(z),z)$, $z\in K$, gives a common radius and uniform continuity of the inverse differentials on smaller charts. Their norms at the centres are bounded away from zero. Shrinking the radius gives the multiplicative estimate on differential norms. Integrating along minimizing geodesics gives \eqref{localLip}.

Take $0<r<\delta/C$ and let $B=\overline B(y_0,r)$. Induction using \eqref{products} and \eqref{localLip} shows that $G_m=g_{m-1}\circ\cdots\circ g_0$ is defined on $B$, and
\begin{equation}\label{contract}
 \Lip(G_m|_B)\le Ce^{-cm},\qquad
 G_m(B)\subset\overline B(y_m,Ce^{-cm}r).
\end{equation}
Each intermediate image lies inside the next inverse chart. By recurrence take $m$ with $\operatorname{dist}(y_m,y_0)<r/3$ and $Ce^{-cm}<1/3$. Then $G_m$ contracts $B$ into its interior. Also $G_m(B\cap K)\subset B\cap K$ by complete invariance. This nonempty complete space contains the fixed point $p$ of the contraction. On a neighbourhood of $p$, $\ph^{mL}\circ G_m$ is the identity. Take $s=mL$ and use \eqref{contract} at the interior point $p$.
\end{proof}

\section{Local dilations and the proof of rigidity}\label{dilations}

A discrete contraction alone does not give the paths we need. For instance, the set $\{0\}\cup\{2^{-j}:j\ge0\}$ is mapped into itself by $x\mapsto x/2$ and has no connected relative neighbourhood of zero. We will construct a continuous family of local CR diffeomorphisms contracting a neighbourhood of the fixed point.

Kim and Yoccoz \cite{KY} obtain a weighted homogeneous model for a smooth CR germ of hypersurface type admitting a CR contraction. Here the hypersurface is embedded and the inverse return map is holomorphic on one side. We give a direct proof in this setting by realizing the defining jet of Section~\ref{jets} as an exact defining equation. The continuous family will come from the homogeneity of this equation.

\subsection{From jets to smooth functions}
Let $G\colon(\C^n,0)\to(\C^n,0)$ be a smooth diffeomorphism germ fixing zero. Suppose that in some norm $\sup_B\|DG\|\le q<1$ on a closed ball $B$ centred at zero. Then $G(B)\subset B$. Fix $N\ge1$ and let
\[
 T\colon\A_0\to\A_0,\qquad T(j_0^Nu)=j_0^N(u\circ G).
\]
For this constant cocycle the exponent space $E_a$ is the sum of the generalized eigenspaces of $T$ for eigenvalues of modulus $e^a$. In particular \eqref{multiplication} holds. Put $\tau=(N+1)\log q$.

\pagebreak[3]
\begin{lemma}\label{realization}
There is a complex linear map $L$ from $\bigoplus_{a>\tau}E_a$ to smooth germs at zero, commuting with conjugation and satisfying $j_0^N(Lv)=v$. For $v\in E_a$ and $w\in E_b$ with $\min\{a,b,a+b\}>\tau$ one has
\begin{equation}\label{exactproduct}
 L(vw)=(Lv)(Lw).
\end{equation}
If $G$ preserves a smooth hypersurface $M=\{\rho=0\}$ through zero, then $Lv$ vanishes on $M$ whenever $v\in (j_0^N\rho)\cap\operatorname{dom} L$. If $G$ is holomorphic on a forward invariant side of $M$, then $Lv$ is holomorphic on that side for every holomorphic jet in the domain of $L$.
\end{lemma}

\begin{proof}
For each $k\ge0$ one has $\|G^\ell\|_{C^k(B)}\le C_k q^\ell$. This follows from contraction for $k=0,1$. For $k\ge2$ the chain rule for $G\circ G^\ell$ and induction on $k$ give
\[
 \|D^k G^{\ell+1}\|_\infty
 \le q\|D^kG^\ell\|_\infty+C_k q^{2\ell},
\]
since each remaining term contains at least two derivatives of $G^\ell$ of lower order. Summing the recurrence gives the claim.

If $j_0^NH=0$, it follows that
\begin{equation}\label{jeterror}
 \|H\circ G^\ell\|_{C^k(B)}
 \le C_{k,N}\|H\|_{C^{\max\{k,N+1\}}(B)} e^{\ell\tau}.
\end{equation}
Indeed, a term involving $D^jH$ gains a factor $q^{\ell\max\{N+1-j,0\}}$ by Taylor's formula at zero and a factor $q^{\ell j}$ from the $j$ derivatives of $G^\ell$. This also covers $k>N+1$.

Let $P$ take a jet to its Taylor polynomial. For $v\in E_a$, $a>\tau$, set
\begin{equation}\label{realizationlimit}
 L_\ell v=P(T^{-\ell}v)\circ G^\ell,\qquad
 Lv=\lim_{\ell\to\infty} L_\ell v .
\end{equation}
Every $L_\ell v$ has jet $v$. With $u=T^{-\ell}v$ we have
\[
 L_{\ell+1}v-L_\ell v
 =\bigl[P(T^{-1}u)\circ G-P(u)\bigr]\circ G^\ell .
\]
The bracket is linear in $u$ and has zero $N$-jet. By Jordan normal form, $\|u\|\le C(1+\ell)^d e^{-\ell a}\|v\|$ for some $d\ge0$. Thus \eqref{jeterror} bounds the $C^k$ norm of the difference by
\[
 C_k(1+\ell)^d e^{\ell(\tau-a)}\|v\|.
\]
This is summable for every $k$ on the same ball. Extending by linearity gives the claimed right inverse to the jet map. It commutes with conjugation by construction.

For $u'=T^{-\ell}w$ the defect $P(u)P(u')-P(uu')$ is bilinear and has zero $N$-jet. Since $T$ is an algebra automorphism, \eqref{jeterror} gives
\[
 \|(L_\ell v)(L_\ell w)-L_\ell(vw)\|_{C^k(B)}
 \le C_k(1+\ell)^{2d} e^{\ell(\tau-a-b)}\|v\|\,\|w\|
\]
after increasing $d$ if necessary. This proves \eqref{exactproduct}.

Every $T$-invariant subspace splits as the sum of its intersections with the $E_a$, since the spectral projections are polynomials in $T$. On such a subspace any linear choice of smooth representatives in place of $P$ gives the same limit for $a>\tau$. The difference of the two choices has zero $N$-jet, so the same linear estimate applies on a common smaller ball. The ideal $\I_0=(j_0^N\rho)$ is invariant by smooth division, and $T^{-1}\I_0=\I_0$ by finite dimensionality. Choose a linear right inverse of multiplication by $j_0^N\rho$ onto $\I_0$, take polynomial representatives of the resulting jets and multiply them by $\rho$. With this choice every approximant for a jet in $\I_0$ vanishes on $M$, since $G$ preserves $M$.

Finally, if $G$ is holomorphic on one side, all its derivatives involving antiholomorphic differentiation vanish at zero by continuity. Hence $T$ and $T^{-1}$ preserve $\HH_0$, the latter by formal inversion. For $v\in\HH_0$ each approximant in \eqref{realizationlimit} with the original choice of $P$ is holomorphic on the invariant side. So is its limit.
\end{proof}

\subsection{The local model}
\begin{proposition}\label{localmodel}
Let $M=\{\rho=0\}\subset\C^n$ be a smooth hypersurface through zero. Let $G$ be a smooth ambient diffeomorphism germ fixing zero, preserving $M$ and both sides, and holomorphic on $\{\rho<0\}$. Suppose every eigenvalue of $DG_0|_{T_0M}$ has modulus less than one.

There is a smooth local diffeomorphism $\Psi$ fixing zero, biholomorphic on the inner side, such that $\Psi(M)=\{Q=0\}$ as germs, where $Q$ is a real-valued polynomial with $dQ_0\ne0$. For some $b_j>0$,
\begin{equation}\label{homogeneous}
 Q(\delta_t z,\overline{\delta_t z})=tQ(z,\bar z),\qquad
 \delta_t z=(t^{b_j}z_j)_{j=1}^n,\qquad t>0 .
\end{equation}
If $M$ has finite type at zero, the weights can be ordered so that $b_j=1/m_j$, where $\mult(M,0)=(m_1,\ldots,m_n)$.
\end{proposition}

\begin{proof}
Write $\rho\circ G=h_G\rho$ and let $\alpha=h_G(0)>0$ be the normal multiplier. Put $A=DG_0$, $V=T_0M$ and $H=V\cap iV$. By one-sided holomorphicity and smoothness, $A$ is complex linear. Hence the isomorphism of real lines
\[
 V/H\longrightarrow T_0\C^n/V,\qquad v+H\longmapsto iv+V
\]
intertwines the induced maps. Thus $\alpha$ is also a tangent eigenvalue. In particular $0<\alpha<1$ and the whole ambient differential is contracting in an adapted norm. Write $r_1,\ldots,r_n$ for the moduli of the complex eigenvalues of $A$. Choose $\max_j r_j<q<1$. By rescaling Jordan chains and shrinking the ball we obtain $\sup_B\|DG\|\le q$. Take $N$ so large that
\begin{equation}\label{threshold}
 \tau=(N+1)\log q<\min\{\log\alpha,\log r_1,\ldots,\log r_n\}.
\end{equation}

Apply the construction of Section~\ref{jets} to $F=G^{-1}$ with $K=\{0\}$ and the point mass at zero. The cocycle \eqref{inversejet} is precisely $T$, and
\[
 \lambda_j=-\log r_j,\qquad \chi=-\log\alpha .
\]
Indeed $F$ has holomorphic Taylor series by formal inversion and its normal multiplier is $\alpha^{-1}$. Equations \eqref{lifts} and \eqref{rlift} give holomorphic jets $Z_j\in E_{\log r_j}$ with independent differentials and a real jet $R\in\I_0\cap E_{\log\alpha}$ with $dR_0=d\rho_0$. Write $R=Q(Z,\overline Z)$ in the jet algebra with $Q$ of degree at most $N$. The polynomial $Q$ is real-valued by uniqueness of the expansion and reality of $R$. The monomial argument giving \eqref{weight} uses only \eqref{multiplication} and linear independence, so it applies at every jet order, without a finite type assumption. Thus each monomial $z^\gamma\bar z^\eta$ occurring in $Q$ satisfies
\begin{equation}\label{monomialweight}
 \sum_j(\gamma_j+\eta_j)\log r_j=\log\alpha .
\end{equation}
This proves \eqref{homogeneous} with $b_j=\log r_j/\log\alpha$. If $M$ has finite type at zero, Theorem~\ref{spectrum} gives $b_j=\lambda_j/\chi=1/m_j$ after reordering.

Put $\Psi=(LZ_1,\ldots,LZ_n)$ using Lemma~\ref{realization}. Since $j_0^N(LZ_j)=Z_j$, the differential of $\Psi$ at zero is invertible. After shrinking the neighbourhood, $\Psi$ is a diffeomorphism and is biholomorphic on the inner side by the lemma. Since all $\log r_j$ are negative, the exponent of each partial product in a monomial of $Q$ is at least $\log\alpha$. By \eqref{threshold} we can therefore apply \eqref{exactproduct} at every multiplication. Since $L$ also commutes with conjugation, we obtain the identity of smooth germs
\begin{equation}\label{exactmodel}
 LR=Q(\Psi,\overline\Psi).
\end{equation}
The left side vanishes on $M$ and has differential $d\rho_0$ at zero. Smooth division gives $LR=u\rho$ with $u(0)=1$. This proves the claimed equality of hypersurface germs and identifies the inner side with $\{Q<0\}$.
\end{proof}

\pagebreak[3]
\subsection{The inverse return map}
\begin{proof}[Proof of Theorem~\ref{rigidity}]
Suppose that $f$ is branched. Choose $S$ and $K$ as in Proposition~\ref{compact}. By Lemma~\ref{positive} there exists an ergodic probability of positive entropy supported on $K$. The smooth extension from Section~\ref{essential} satisfies \eqref{division} and has invertible complex differential along $K$. By Corollary~\ref{entropy} all tangent exponents are positive. Lemma~\ref{closing} gives $p\in K$ and $s\ge1$ such that $\ph^s(p)=p$ and the inverse branch of $\ph^s$ fixing $p$ has contracting differential there.

Every point of this periodic orbit belongs to $K$ and is regular. The smooth ambient extension of $f^s$ therefore has a local inverse $G$ fixing $p$ and restricting to this branch. Positivity of the transverse multiplier in \eqref{division} along the orbit implies that $G$ preserves both sides of $M$. On the inner side it is the holomorphic inverse of $f^s$.

Apply Proposition~\ref{localmodel} in coordinates centred at $p$. The restriction of $\Psi$ to $M$ is a CR diffeomorphism by smoothness and one-sided holomorphicity. Write $M_0=\{Q=0\}$ and let $V=\Psi^{-1}(M_0\cap B(0,r))$ for $r>0$ sufficiently small. By \eqref{homogeneous} and positivity of the weights, every $\delta_t$ with $0<t\le1$ maps $M_0\cap B(0,r)$ into itself. Thus
\[
 C_t=\Psi^{-1}\circ\delta_t\circ\Psi
\]
is defined on $V$ for $0<t\le1$ and is a local CR diffeomorphism into $V$. By Lemma~\ref{cr}, $e(C_t(x))=e(x)$ for $x\in V$. For $x\in S\cap V$ the path $t\mapsto C_t(x)$ stays in $S\cap V$ and extends at $t=0$ to $p\in K\subset S$. At $t=1$ it equals $x$. The paths lie in $S$ even if the dilations do not preserve $K$. This makes $S\cap V$ a path connected relative neighbourhood of $p$, contrary to Proposition~\ref{compact}.

It follows that $f$ is unbranched. Pinchuk's lemma \cite{Pinchuk}, in the form recalled in \cite[Lemma 2.2]{Ops}, states that an unbranched proper holomorphic self-map of a smoothly bounded domain is an automorphism. This completes the proof.
\end{proof}

\begin{remark}
The dimension hypothesis enters when passing from interior branching to a critical point on the boundary. In one variable $z\mapsto z^d$ on the disc has degree $d\ge2$ and no critical point on the unit circle. Positive entropy and repelling periodic points alone are consistent with this example. The additional obstruction comes from the sets $A_j$ accumulating at the periodic point.
\end{remark}

\end{document}